\documentclass[11pt]{amsart}

\usepackage{amsmath,amssymb,amsfonts,amsthm}
\usepackage{url,xcolor,hyperref}
\definecolor{darkblue}{rgb}{0.0,0,0.7}
\definecolor{darkred}{rgb}{0.68,0,0}
\definecolor{darkgreen}{rgb}{0,.28,0}
\hypersetup{colorlinks=true,citecolor=darkblue,linkcolor=darkblue,urlcolor=darkblue,
 pdftitle={Integer realizations of triangulations on a quasipolynomial grid},pdfauthor={Igor Pak}}
\newcommand{\defn}[1]{\emph{\color{darkblue}#1}}

\makeatletter
\def\th@plain{\thm@notefont{}\itshape}
\def\th@definition{\thm@notefont{}\normalfont}
\makeatother
\newtheorem{thm}{Theorem}[section]
\newtheorem{lemma}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}

\theoremstyle{definition}

\numberwithin{equation}{section}
\def\rr{\mathbb R}
\def\zz{\mathbb Z}
\def\pp{\mathbb P}

\def\De{\Delta}

\def\.{\hskip.06cm}
\def\ts{\hskip.03cm}

\DeclareMathOperator{\weight}{wt}
\title[Integer realizations of triangulations]
{Integer realizations of triangulations on a quasipolynomial grid}
\author[Igor Pak]{Igor Pak}
\address[Igor Pak]{Department of Mathematics, UCLA, Los Angeles, CA 90095.}
\email{\texttt{pak@math.ucla.edu}}
\date{December 21, 2026}
\begin{document}

\begin{abstract}
We prove that every simple triangulation on $n$ vertices is the graph
of a convex polytope with integer coordinates bounded by $n^{O(\log n)}$.
The realization can be computed in polynomial time.  We construct a weighted
Tutte drawing with conductances $1$ and $16n^2$ and minimum facial area
$n^{-O(\log n)}$.  The weights come from a rooted spanning forest compatible
with a logarithmic sequence of contractions.  The all-minors matrix-tree
theorem expresses each facial area as a ratio of positive forest sums.
An elementary geometric estimate bounds the loss of area in one expansion
round.  Maxwell--Cremona lifting and rounding complete the construction.
\end{abstract}
\maketitle
\vskip-1.5cm

\section{Introduction}\label{s:intro}

\subsection{Main result}
Steinitz's theorem states that the graphs of three-dimensional convex polytopes
are precisely the simple $3$-connected planar graphs, also called
\defn{polyhedral graphs}.  Its rational form gives
a realization with integer vertex coordinates; see the classical monograph
of Steinitz and Rademacher~\cite{SR34} and Ziegler's exposition~\cite[Ch.~4]{Zie95}.
The \defn{quantitative Steinitz problem} asks how large these integers must be
as a function of the number of vertices.  The possibility of a polynomial
bound is a longstanding question~\cite[Problem~4.16]{Zie95}; for triangulations
it was also explicitly conjectured in~\cite[$\S$6.1]{PW}.

A \defn{simple triangulation} \ts is a simple planar graph where every face,  
including the outside face, is a triangle.  We consider triangulations with $n\ge4$ vertices.
An \defn{integer convex realization} is a three-dimensional convex polytope
with integer vertex coordinates and the prescribed edge graph.
Our main result gives a quasipolynomial bound for every triangulation.

\smallskip

\begin{thm}\label{thm:main}
There is an absolute constant $C$ such that every simple 
triangulation on $n\ge4$ vertices has an integer convex realization with
coordinates at most $n^{C\log n}$.
Such a realization can be computed using polynomially many bit operations.
\end{thm}

\smallskip

It follows from the proof that one can take $C=41$ for all $n\ge 4$, and $C=21.94$ 
for large enough~$n$.  We omit this calculation.

\subsection{Previous quantitative bounds}\label{ss:history}
The early proofs of Steinitz's theorem proceed by local operations reducing
a polyhedral graph to a tetrahedron.  Reversing the operations proves
realizability, but controlling the coordinate growth requires further ideas.
Onn and Sturmfels~\cite{OS94} initiated the explicit quantitative study, giving
a bound $n^{O(n^3)}$ for the largest integer coordinate.  Richter-Gebert's
analysis of barycentric embeddings and lifting improved the general bound
to $2^{O(n^2)}$ and gave an exponential bound when a triangular face is
available~\cite[$\S$13.2]{RG96}.

Rib\'o Mor, Rote and Schulz~\cite{RRS} obtained $2^{O(n)}$ for arbitrary
polyhedral graphs.  Their method treats triangular, quadrilateral and
pentagonal outer faces and controls the determinants that occur in the
barycentric construction.  Buchin and Schulz~\cite{BS10} improved the required
spanning-tree estimates.  Combined with the construction of~\cite{RRS}, these
give bounds $O(147.71^n)$ in general, and $O(27.94^n)$ when a
triangular face is present; see the update in the preprint version
of~\cite[p.~3]{RRS}.  These are bounds for each coordinate.

An important algorithmic precedent is the work of Das and Goodrich~\cite{DG}.
They realize triangulations using a logarithmic hierarchy of contractions
of independent sets, followed by local geometric expansions.  Their
Theorem~2.1 gives polynomial bit complexity and a linear number of arithmetic
operations.  Our construction uses the same general form of hierarchy.
The additional issue is to limit the \emph{multiplicative loss of area}
at each level, so that logarithmically many levels still give a
quasipolynomial bound on the coordinates.

Polynomial bounds were previously obtained for important special classes.
A \defn{stacked polytope} is obtained from a simplex by repeatedly placing
a new vertex beyond one facet and beneath all the others.  Demaine and
Schulz~\cite{DS17} proved that stacked polytopes in every fixed dimension
admit polynomial integer realizations.  In dimension three, their final
bound has coordinate ranges $O(n^8)$.  
Their proof combines balanced constructions with rounding.  Igamberdiev and
Schulz~\cite{IS16} obtained polynomial bounds for their duals, called
\defn{truncated polytopes}, and developed quantitative methods for passing
to a dual polytope.
Theorem~\ref{thm:main} gives one quasipolynomial bound for all triangulations,
without a restriction on their recursive structure.

\subsection{Different coordinate ranges}
There is a related line of work in which the three coordinate ranges are
allowed to differ substantially.  Schulz~\cite{Sch11} constructed integer
realizations of arbitrary polyhedral graphs with one coordinate in
$[0,2(n-2)]$, at the expense of bounds $2^{O(n^2\log n)}$ in the other
two coordinates.  Pak and Wilson~\cite{PW} constructed realizations of
triangulations in a box
\begin{equation}\label{eq:PW}
 4n^3\ \times\ 8n^5\ \times\ (500n^8)^{\tau(G)}.
\end{equation}
Here $\tau(G)\le n$ is the \emph{shedding diameter}, defined in~\cite{PW}
from vertex-removal orders.  For triangulations whose vertices form a
square grid and whose triangles each lie in a subgrid of fixed side length,
their method gives height $\exp O(\sqrt n\log n)$ and retains polynomial
bounds in the two horizontal directions.

Theorem~\ref{thm:main} controls all three coordinates simultaneously.
It does not retain the two polynomial ranges in~\eqref{eq:PW}.
The question of obtaining two polynomial ranges and a quasipolynomial
third range is discussed in~$\S$\ref{s:remarks}.

For comparison, small planar drawings are much easier to obtain.
For example, B\'ar\'any and Rote~\cite{BR06} give strictly convex drawings of
$3$-connected planar graphs on an $O(n^2)\times O(n^2)$ integer grid.
A bound on the planar coordinates alone does not control a convex lifting.
In the present proof, the planar drawing and its positive equilibrium
weights are chosen together.

\subsection{Method of proof}\label{ss:method}
Our geometric starting point is the correspondence between equilibrium
stresses and polyhedral liftings, going back to Maxwell~\cite{Max64} and
usually called the \defn{Maxwell--Cremona correspondence}; see also
Cremona~\cite{Cre72} and Whiteley~\cite{Whi82}.
Tutte's barycentric drawing theorem~\cite{Tutte} provides the required
planar embedding.  These ingredients underlie many quantitative proofs
of Steinitz's theorem, including~\cite{RG96,RRS}.  With integer weights,
the drawing is rational, and the matrix-tree theorem controls its
denominators.  Clearing these denominators gives an exact integer
realization, but the resulting grid may be much larger than the
geometric features of the drawing require.

Choosing the weights is also an established approach to improving Tutte
drawings.  Hopcroft and Kahn~\cite{HK92} studied weighted spring embeddings
in connection with three-dimensional realizations.  More recently,
Chiu, Eppstein and Goodrich~\cite{CEG} studied several weight choices,
including weights derived from depths in rooted spanning trees.
Our choice uses a single rooted spanning forest compatible with every
level of a contraction hierarchy.  Its edges have weight $H=16n^2$;
all other edges have weight one.

The proof has three steps.  First, we reduce the triangulation to $K_4$
in at most $L$ rounds.  The vertices removed in one round form an
independent set.  A rooted forest containing all the contraction edges
can be chosen consistently through the entire hierarchy
($\S$\ref{s:contractions}).

Second, we express the area of each face as a ratio of two sums of weights
of rooted forests.  This is a consequence of Chaiken's all-minors
matrix-tree theorem~\cite{Chaiken}; planarity makes all terms in the
numerator positive ($\S$\ref{s:forests}).  We replace the contraction
weights by a common parameter~$t$, and let $t\to\infty$.
Faces that survive retain a positive limiting area.  The area of a
collapsed face is asymptotic to a positive constant times $1/t$,
and a short geometric argument bounds that constant from below.
A tree exchange estimate controls
the common denominator.  Together these facts show that reversing
one round decreases the minimum facial area by at most a factor $2H$
($\S$\ref{s:expansion}).

Finally, the resulting drawing has minimum doubled facial area at least
$(2H)^{-(L+1)}$.  We lift it to a convex cap and round its coordinates
at a scale determined by this area bound and the largest weight.
The rounding argument preserves the orientations of all triangles
and the strict convexity at all interior edges
($\S$\ref{s:rounding}).  Thus it gives a grid bound in terms of
geometric separation, without clearing the drawing's common denominator.

\section{Contractions and a compatible forest}\label{s:contractions}

Throughout, let $n$ is the number of vertices of the original graph. 
The proof gives the explicit
bound $[0,M]^3$, where
\begin{equation}\label{eq:parameters}
 H=16n^2,\qquad
 L=\left\lceil\frac{\log(n-3)}{\log(6/5)}\right\rceil,\qquad
 M=288nH(2H)^{2(L+1)}.
\end{equation}
Here and below, $\log$ is the natural logarithm.  We make no attempt to optimize these constants.

  Fix a triangular outer face with vertex set $B=\{b_1,b_2,b_3\}$. Its vertices are retained throughout. A \emph{$B$-rooted spanning forest} is a spanning forest with exactly three components, each containing exactly one vertex of $B$. A \emph{star forest} is a disjoint union of stars. We call the graphs before and after a contraction round \emph{fine} and \emph{coarse}, respectively.

An edge of a triangulation with more than four vertices is \emph{contractible} if identifying its endpoints and suppressing parallel edges gives another simple triangulation. This holds if and only if the endpoints have exactly their two facial common neighbors. Indeed, in an $N$-vertex triangulation, contraction and suppression remove one edge plus one for each common neighbor; the required count $3(N-1)-6$ is obtained exactly when there are two. The resulting simple planar graph is then a triangulation. Only the two faces incident to the contracted edge disappear; the other faces survive bijectively.

\begin{lemma}\label{lem:hierarchy}
There is a sequence
\[
 G_0=K_4,\ G_1,\ldots,G_\ell=G,\qquad \ell\le L,
\]
in which $G_{j-1}$ is obtained from $G_j$ by contracting a star forest $F_j$. The removed leaves form an independent set in $G_j$, and each is contracted to a surviving vertex along a currently contractible edge. The outer face $B$ survives. Every fine face either collapses at its unique removed vertex or survives bijectively as a coarse face.
\end{lemma}

\begin{proof}
Every vertex $u$ in a triangulation with more than four vertices has a contractible incident edge. Its cyclic neighbor sequence bounds the disk formed by its incident faces. Edges between nonconsecutive neighbors lie in the complementary disk and form a noncrossing chord system. Complete these chords to a triangulation of the abstract neighbor polygon and choose an ear vertex $v$, incident to no diagonal. No chord joins $v$ to a nonconsecutive neighbor of $u$, so $u,v$ have exactly their two facial common neighbors. For a three-vertex neighbor polygon the conclusion is immediate.

Suppose that $m>1$ interior vertices remain. Their induced graph is planar and can be colored with six colors: repeatedly remove a vertex of degree at most five and then color in reverse order. One color class contains at least $m/6$ vertices. Select exactly $\lceil m/6\rceil$ of them, forming an independent set $I$. This number is at most $m-1$.

Process $I$ sequentially, contracting each $u\in I$ along a currently contractible edge $uv$; call $v$ its \emph{parent}. Earlier contractions leave every edge and face incident to an unprocessed selected vertex unchanged, since the selected vertices are pairwise nonadjacent. Thus $v\notin I$, and the chosen edges form a star forest with centers outside $I$. At least one interior vertex remains, so every contraction occurs before the graph reaches $K_4$. The outer face is unchanged.

Every fine face contains at most one selected vertex. A face containing none is unchanged. A face containing one either collapses at its contraction or thereafter has only surviving vertices. This proves the asserted face correspondence.

The number of interior vertices decreases to at most $5m/6$. After at most $L$ rounds it is one. The remaining triangulation is $K_4$.
\end{proof}

The parents must be chosen sequentially. Earlier contractions can add edges between the neighbors of an unprocessed vertex, making a previously contractible incident edge no longer contractible. They do not change its own incident edges or faces.

\begin{lemma}\label{lem:forest}
There are $B$-rooted spanning forests $T_j\subseteq G_j$ such that $F_j\subseteq T_j$ and contracting $F_j$ sends $T_j$ to $T_{j-1}$. Give the edges of $T_\ell$ weight $H$ and all other edges of $G$ weight $1$. After contractions, aggregate parallel weights and discard loops. Every current edge has weight
\begin{equation}\label{eq:aggregate}
 c_e=H\,\mathbf1_{\{e\in T_j\}}+o_e,
 \qquad o_e\in\zz_{\ge0},\qquad
 \sum_e o_e\le2n-3.
\end{equation}
Every current edge has positive integer weight.
\end{lemma}

\begin{proof}
For $G_0$, take one edge from its interior vertex to a boundary vertex. Inductively, choose one fine preimage of each edge of $T_{j-1}$ and add all edges of $F_j$. Each coarse rooted component lifts to a connected fine component containing the same root. If $G_j$ has $n_j$ vertices, the lifted graph has
\[
 (n_j-n_{j-1})+(n_{j-1}-3)=n_j-3
\]
edges and three connected components, so it is a rooted spanning forest.

At the original level, $T_\ell$ has $n-3$ edges, whereas $G$ has $3n-6$ edges. Thus there are $2n-3$ unit-weight edges outside the forest. Their surviving contributions are the numbers $o_e$. Two uncontracted edges of $T_\ell$ cannot become parallel: together with the contracted forest paths, they would give a cycle in $T_\ell$. Contracted forest edges become loops and are discarded. These facts prove~\eqref{eq:aggregate}.
\end{proof}

\section{A positive formula for facial areas}\label{s:forests}

For $x,y\in\rr^2$, write $[x,y]=\det(x,y)$.  In a planar drawing,
write $p_v=(x_v,y_v)$ for the position of a vertex $v$ and use doubled areas:
\[
 \De(a,b,c)=[p_b-p_a,p_c-p_a].
\]
Place $b_1,b_2,b_3$ at $(0,0),(1,0),(0,1)$, respectively, listing both the boundary and each bounded face counterclockwise in the plane. For positive edge weights, or \emph{conductances}, $c_e$, the \emph{weighted Tutte drawing} is defined by
\begin{equation}\label{eq:equilibrium}
 \sum_{w\sim v}c_{vw}(p_w-p_v)=0,
 \qquad v\notin B.
\end{equation}
Let $U=V(G)\setminus B$ and let $\mathcal L$ be the weighted Laplacian:
its diagonal entry at $v$ is $\sum_{w\sim v}c_{vw}$, and its off-diagonal
entry at $v,w$ is $-c_{vw}$ for an edge and zero otherwise.
The Dirichlet matrix $\mathcal L_{UU}$ is positive definite, so the drawing
is unique.  The weighted form of Tutte's theorem gives an embedding with
all bounded facial triangles positively oriented; see~\cite{HK92,RRS,Tutte}.

Let $\mathcal F_B$ be the set of $B$-rooted spanning forests, and put
\[
 D=\sum_{F\in\mathcal F_B}\weight(F),\qquad
 \weight(F)=\prod_{e\in F}c_e.
\]
By the matrix-tree theorem, $D=\det\mathcal L_{UU}$.

\begin{lemma}\label{lem:facial}
For a consistently oriented bounded facial triangle $f=(a,b,c)$,
\begin{equation}\label{eq:facial}
 \De_f=\frac{N_f}{D},\qquad
 N_f=\sum_{\substack{F\in\mathcal F_B:\\
                a,b,c\text{ belong to distinct components}}}\weight(F).
\end{equation}
In particular, $N_f$ is a polynomial with nonnegative coefficients in the edge conductances.
\end{lemma}

\begin{proof}
Order the boundary vertices first and form
\[
 K=\begin{pmatrix}I_3&0\\ \mathcal L_{UB}&\mathcal L_{UU}\end{pmatrix},
 \qquad
 P=K^{-1}\begin{pmatrix}I_3\\0\end{pmatrix}.
\]
The rows of $P$ give the barycentric coordinates of the drawing, and $\det K=D$. Since each row sums to one and $p_v=(P_{v2},P_{v3})$,
\[
 \det P_{(a,b,c),B}
 =\det\begin{pmatrix}1&x_a&y_a\\1&x_b&y_b\\1&x_c&y_c\end{pmatrix}
 =\De_f.
\]
Jacobi's complementary-minor identity writes this determinant as a signed minor of $\mathcal L$, with rows $U$ and columns $V(G)\setminus\{a,b,c\}$, divided by $D$. The all-minors matrix-tree theorem~\cite{Chaiken} expands the numerator into forests whose three components each contain one boundary vertex and one facial vertex. After the deletion-order signs cancel, a forest's sign is the parity of its pairing between the two ordered triples.

The three paths from the facial vertices to their roots are vertex-disjoint. They preserve cyclic order, so their pairing is a cyclic permutation of three elements and has positive sign. This also covers faces meeting $B$: draw a small closed curve inside $f$ and another in the outer face surrounding the drawing, and extend the paths to these curves through disjoint endpoint neighborhoods. A common vertex initially contributes a path of length zero. The extended paths are disjoint arcs in an annulus, and both triples are read counterclockwise in the plane. Thus every forest contributes its weight positively, proving~\eqref{eq:facial}.
\end{proof}

The facial hypothesis is used in the cyclic-order argument.  A directed
version of the area identity appears in~\cite[Lemma~16]{Maz26}; the proof
above gives the specialization needed here directly from the all-minors theorem.

\section{One expansion round}\label{s:expansion}

Consider $G_j\to G_{j-1}$, write $F=F_j$, and put $k=|F|$.
Let $\delta$ be the minimum doubled bounded facial area in the coarse drawing.
We will prove that every fine face has doubled area at least $\delta/(2H)$.

Replace the distinguished contribution $H$ on each edge of $F$ by a parameter $t>0$, so its aggregate conductance is $t+o_e$. All other contributions remain fixed. Let $D(t),N_f(t)$ be the resulting forest polynomials and let $D_0$ be the coarse Dirichlet determinant. Their coefficients are nonnegative, and their degrees are at most $k$, since a forest uses each distinguished edge at most once. Writing $[t^k]Q(t)$ for the coefficient of $t^k$ in $Q(t)$, contraction gives
\begin{equation}\label{eq:leadingD}
 [t^k]D(t)=D_0.
\end{equation}

\subsection{The denominator estimate}

\begin{lemma}\label{lem:probability}
With $H=16n^2$,
\begin{equation}\label{eq:q}
 q:=\frac{H^kD_0}{D(H)}\ge\frac78>\frac12.
\end{equation}
\end{lemma}

\begin{proof}
View an aggregate edge of weight $H+o_e$ as parallel contributions: one distinguished edge of weight $H$ and an ordinary edge of weight $o_e$, omitting the latter if zero. Identify the three boundary roots and discard loops. Rooted spanning forests correspond, weight for weight, to spanning trees of this multigraph, and $T_j$ becomes a spanning tree. Choose a random spanning tree $S$ with probability $\weight(S)/D(H)$.

Fix a distinguished edge $e$. Its deletion from $T_j$ defines a cut crossed by no other distinguished edge. The total weight $W_e$ of the other cut edges is at most $2n-3$.

If $S$ omits $e$, choose the first cut edge $g$ on its path between the endpoints of $e$. Then $S'=S-g+e$ contains $e$, and $(S',g)$ determines $S=S'-e+g$. Moreover,
\[
 \weight(S)=\frac{c_g}{H}\weight(S').
\]
Summing over the possible pairs $(S',g)$ gives
\[
 \pp(e\notin S)\le\frac{W_e}{H}\pp(e\in S)
 \le\frac{2n-3}{H}.
\]
A union bound over the $k\le n$ distinguished edges of $F$ gives
\[
 \pp(F\text{ is entirely present})
 \ge1-\frac{n(2n-3)}{16n^2}\ge\frac78.
\]
The event refers to the distinguished copies, not to the aggregate edges. Contracting those copies shows that its probability is exactly $H^kD_0/D(H)$, proving~\eqref{eq:q}.
\end{proof}

\subsection{Faces that survive}

A fine face that does not collapse maps bijectively to a coarse face $\bar f$. Its highest numerator coefficient is
\[
 [t^k]N_f(t)=D_0\De_{\bar f}.
\]
By Lemma~\ref{lem:facial}, all remaining coefficients are nonnegative. Consequently,
\begin{equation}\label{eq:survive}
 \De_f(H)\ge q\De_{\bar f}\ge\delta/2.
\end{equation}

\subsection{Faces that collapse}

Suppose that $u$ contracts to $v$. Write $p_x(t)$ for the fine positions. As $t\to\infty$, these positions converge to the coarse drawing, with each removed vertex identified with its parent. Indeed, the equilibrium drawing minimizes Dirichlet energy. The coarse drawing pulled back to the fine graph is a trial placement with energy independent of $t$, so
\[
 \sum_{uv\in F}\|p_u(t)-p_v(t)\|^2=O(t^{-1}).
\]
All positions lie in the fixed outer triangle. In any subsequential limit, summing equilibrium over a contraction component disjoint from $B$ gives its coarse interior equation; a component meeting $B$ has its prescribed root position. The coarse solution is unique, proving convergence. Denote its positions by $p_x$.

The removed vertices are independent, so $uv$ is the only edge of $F$ incident to $u$. Its equilibrium equation is
\[
 (t+o_{uv})(p_u(t)-p_v(t))
 =\sum_{\substack{x\sim u\\x\ne v}}c_{ux}(p_x(t)-p_u(t)).
\]
It follows directly that
\begin{equation}\label{eq:force}
 t(p_u(t)-p_v(t))\longrightarrow
 F_u:=\sum_{\substack{x\sim u\\x\ne v}}c_{ux}(p_x-p_v).
\end{equation}
Let $f$ be either positively oriented bounded face incident to $uv$, and let $w$ be its third vertex. Then
\begin{equation}\label{eq:collapsedlimit}
 t\De_f(t)\longrightarrow
 c_f:=\bigl|[F_u,p_w-p_v]\bigr|.
\end{equation}

\begin{lemma}\label{lem:force}
For every collapsed face, $c_f\ge\delta$.
\end{lemma}

\begin{proof}
List the fine neighbors of $u$ in counterclockwise order as
\[
 (v,a_1,\ldots,a_r),\qquad r\ge2.
\]
The collapsed faces, with their positive orientations, are $uva_1$ and $ua_rv$. The other faces $ua_i a_{i+1}$ survive as the consecutive bounded coarse faces $va_i a_{i+1}$. Thus $a_1,\ldots,a_r$ form a consecutive arc in the coarse cyclic neighbor sequence of $v$. Put $q_i=p_{a_i}-p_v$ for these vertices.

For $2\le i\le r-1$, the fine edge $ua_i$ is the unique preimage of its coarse edge. Before $u$ is processed, no incident edge has changed. At the contraction of $uv$, an existing edge $va_i$ would make $a_i$ a third common neighbor of $u,v$, contrary to contractibility. Afterwards the image edge has the two incident faces
\[
 va_{i-1}a_i,\qquad va_i a_{i+1},
\]
both with only surviving vertices. A later parallel-edge merger would have to delete one of these incident triangles, which is impossible. At either endpoint, both original fine edges $ua_i$ and $va_i$ exist and contribute at least one to the coarse conductance.

For an interior parent $v$, list all its coarse neighbors counterclockwise
as $a_1,\ldots,a_m$, beginning with this arc, and put $q_i=p_{a_i}-p_v$.
If $c_i$ is the coarse conductance of $va_i$, the preceding observation gives
\[
 F_u=\alpha q_1+\sum_{i=2}^{r-1}c_iq_i+\beta q_r,
 \qquad
 1\le\alpha\le c_1-1,\quad 1\le\beta\le c_r-1.
\]
The coarse equilibrium equation $\sum_{i=1}^m c_iq_i=0$ therefore writes
$-F_u$ as a sum over the complementary arc:
\[
 -F_u=(c_r-\beta)q_r+\sum_{i=r+1}^m c_iq_i+(c_1-\alpha)q_1.
\]
Every coefficient in both sums is at least one.

One of these two arcs has angular span at most $\pi$.  Let $q,q'$ be its
first and last vectors and let $W$ be its weighted sum.  Then
\[
 [q,W]\ge\delta,\qquad [W,q']\ge\delta.
\]
Indeed, all summands in either determinant are nonnegative, while the
summand from the adjacent ray is at least the doubled area of a coarse
face, hence at least $\delta$.  If the shorter arc is the original one,
then $(q,q',W)=(q_1,q_r,F_u)$; otherwise it is $(q_r,q_1,-F_u)$.
In either case,
\begin{equation}\label{eq:force-bound}
 [q_1,F_u]\ge\delta,\qquad [F_u,q_r]\ge\delta.
\end{equation}

If $v$ is on the boundary, the original arc lies in the outer triangle's
angle at $v$, of width less than $\pi$.  It cannot cross the exterior
sector, since consecutive rays bound surviving bounded faces.
The same nonnegative-sum argument, now applied directly to
$F_u=\sum_{i=1}^r c_{ua_i}q_i$, proves~\eqref{eq:force-bound}.

Finally, the two limits in~\eqref{eq:collapsedlimit} are respectively $[q_1,F_u]$ and $[F_u,q_r]$. This proves the lemma.
\end{proof}

A forest counted by $N_f(t)$ cannot contain any parallel copy of $uv$. Hence $N_f(t)$ has degree at most $k-1$. Equations~\eqref{eq:leadingD} and~\eqref{eq:collapsedlimit}, together with Lemma~\ref{lem:force}, give
\[
 [t^{k-1}]N_f(t)=D_0c_f,\qquad c_f\ge\delta.
\]
Again using coefficientwise positivity,
\begin{equation}\label{eq:collapse}
 \De_f(H)\ge
 \frac{H^{k-1}D_0c_f}{D(H)}
 =\frac qH c_f\ge\frac{\delta}{2H}.
\end{equation}
Together, \eqref{eq:survive} and~\eqref{eq:collapse} establish the required one-round estimate.

\begin{prop}\label{prop:area}
The original weighted Tutte drawing, with weights $H$ on $T_\ell$ and $1$ elsewhere, has minimum doubled bounded facial area at least
\begin{equation}\label{eq:delta}
 (2H)^{-(\ell+1)}\ge(2H)^{-(L+1)}.
\end{equation}
\end{prop}

\begin{proof}
At the $K_4$ level, exactly one distinguished forest edge remains. The total conductance incident to its interior vertex is at most $H+2n-3\le2H$, and each incident conductance is at least one. The three face areas are the three barycentric coordinates of that vertex, so their minimum is at least $1/(2H)$. Apply the estimate $\delta_{\rm fine}\ge\delta_{\rm coarse}/(2H)$ through the $\ell$ rounds.
\end{proof}

\section{Lifting and rounding}\label{s:rounding}

We include the quantitative final step so that the claimed coordinate bound does not depend on clearing the denominators of the Tutte drawing. Maxwell lifting and its use for grid realizations are standard; see~\cite{RRS}.

\begin{lemma}\label{lem:round}
Suppose a straight-line triangulation of the triangle
$\Omega=\operatorname{conv}\{(0,0),(1,0),(0,1)\}$ has $n\ge4$ vertices and exactly three boundary vertices. Assume every doubled face area is at least $\delta>0$ and the drawing has equilibrium conductances in $[1,R]$. Adding the outer face gives a triangulation with an integer convex realization in $[0,M]^3$, where
\[
 M=\left\lceil\frac{288nR}{\delta^2}\right\rceil.
\]
\end{lemma}

\begin{proof}
Orient an interior edge from $a$ to $b$, and let $f_L,f_R$ be the faces on its left and right. Define their affine height functions by
\begin{equation}\label{eq:planejump}
 \ell_{f_L}(x)-\ell_{f_R}(x)=c_{ab}[p_b-p_a,x-p_a].
\end{equation}
The increments sum to zero around every interior vertex by its equilibrium equation. These circuits generate the cycle space of the bounded-face dual, so fixing one plane determines all the others consistently. The planes agree on their shared edges and define a continuous piecewise affine surface. Formula~\eqref{eq:planejump} makes every interior bend strictly convex. Along a segment avoiding the vertices, the slope increases at each edge crossing; by continuity the surface is globally convex.

Normalize one face plane to zero. For $x\in\Omega$, the determinant in~\eqref{eq:planejump} has absolute value at most one. There are $2n-5$ bounded faces, so a simple dual path has fewer than $2n$ edges and $|\ell_f(x)|\le2nR$. Subtract the affine interpolant of the three boundary heights, whose absolute value on $\Omega$ is also at most $2nR$. Convexity and zero boundary values now place the cap in heights $[-4nR,0]$. Divide heights by $4nR$, placing all lifted vertices in $[0,1]^2\times[-1,0]$.

Let adjacent faces $f=abc$ and $g$ share $ab$, and let $d$ be the third vertex of $g$. Write $\widehat p_v$ for the scaled lifted points. Subtracting the plane of $f$ from the height coordinate, then using~\eqref{eq:planejump}, gives
\begin{equation}\label{eq:localdet}
 \left|\det(\widehat p_b-\widehat p_a,\widehat p_c-\widehat p_a,
                  \widehat p_d-\widehat p_a)\right|
 =\frac{c_{ab}\De_f\De_g}{4nR}
 \ge\frac{\delta^2}{4nR}.
\end{equation}

Round every coordinate to the nearest multiple of $1/M$. Keep the outer vertices fixed, as they already lie on this grid. Each coordinate changes by at most $1/(2M)$, and every entry of a coordinate-difference matrix changes by at most $1/M$. Both before and after rounding, the coordinates lie in the same unit coordinate intervals. Along the interpolation between them, the cofactors of a $3\times3$ difference matrix have absolute value at most two. Therefore its determinant changes by at most $18/M$. The corresponding bound for a planar $2\times2$ determinant is $4/M$.

The spatial error is at most $\delta^2/(16nR)$, one quarter of the margin in~\eqref{eq:localdet}. Since $0<\delta\le1$,
\[
 4/M\le\delta^2/(72nR)<\delta.
\]
Thus every projected face keeps its orientation and every lifted interior edge keeps its strict convexity sign.

We verify that the rounded projection is still a triangulation of $\Omega$.
Consider the piecewise affine map from the original disk to the rounded
drawing.  The sum of the winding numbers of its oriented triangular
boundaries is the winding number of the fixed outer boundary, since
internal sides cancel.  Every triangle is positively oriented.  Thus,
away from the images of the edges, each point of $\Omega$ is covered
once and each exterior point is covered zero times.  In particular,
triangle interiors do not overlap.  The map is open at every interior
point: this is immediate inside a face or an edge, and at a vertex
the positive angles of the incident triangles turn a positive integral
number of times around its image.  Two distinct interior points with
the same image would consequently force overlapping triangle interiors;
an interior point mapping to the boundary would force an image outside
$\Omega$.  Both are impossible.  The boundary is fixed, so the map is
a homeomorphism onto $\Omega$.

The rounded heights now define a continuous piecewise affine function $h$ on $\Omega$. The same segment argument proves that $h$ is convex. For a mesh triangle $\tau$, its affine height function $\ell_\tau$ supports $h$, so $h\ge\ell_\tau$ on $\Omega$. Its contact set
\[
 C_\tau=\{x\in\Omega:h(x)=\ell_\tau(x)\}
\]
is convex and contains $\tau$. If it contained a point outside $\tau$, its convexity would force equality on an open part of a triangle adjacent across an interior side of $\tau$. Those two affine planes would coincide, contradicting their strict bend. Thus $C_\tau=\tau$: every mesh triangle is exactly an exposed triangular facet.

The boundary heights are zero, so $h\le0$. Since there is an interior vertex, a strict bend makes $h$ nonaffine. A convex function attaining its maximum at an interior point is constant, so $h<0$ on the interior of $\Omega$. Therefore
\[
 P=\{(x,z):x\in\Omega,\ h(x)\le z\le0\}
\]
is a three-dimensional convex polytope with precisely the mesh triangles as lower facets and the outer triangle as its upper facet. It is the convex hull of the lifted vertices: its lower and upper points are barycentric combinations of the corresponding triangle vertices, and each vertical segment joins such points. Every mesh vertex is extreme in one of the exposed triangular facets. Hence no vertex or edge is lost, and the graph is the prescribed triangulation.

Finally multiply coordinates by $M$ and translate the vertical coordinate by $M$. All coordinates are integral and lie in $[0,M]^3$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The original drawing has conductances exactly $1$ and $H$. Apply Proposition~\ref{prop:area} and Lemma~\ref{lem:round} with
\[
 R=H,\qquad \delta=(2H)^{-(L+1)}.
\]
This gives the box in~\eqref{eq:parameters}. Since $H=16n^2$ and $L=O(\log n)$, its side has logarithm $O((\log n)^2)$. For $n=4$ there are no contraction rounds and $L=0$, so the same argument applies directly.

All steps have polynomial bit complexity. The hierarchy and rooted forest are constructed by elementary graph operations. The original Dirichlet matrix is an integer matrix with diagonal entries at most $nH$, and Hadamard's inequality gives
\[
 1\le D\le(nH)^{n-3}.
\]
The planar coordinates have common denominator $D$ and lie in $[0,1]$,
so they have $O(n\log n)$ bits.  Each plane increment in~\eqref{eq:planejump}
uses only differences and products of these coordinates and an integer
weight.  Summing along at most $2n$ dual edges, normalizing the boundary
heights, and scaling therefore preserve polynomial bit length.  Exact
linear algebra, lifting, and rounding all use polynomially many bit
operations. The integer $L$ can be computed as the least $k\ge0$ satisfying $6^k\ge(n-3)5^k$.
\end{proof}

\section{Final remarks and open problems}\label{s:remarks}

\subsection{Polynomial coordinates}
The gap between Theorem~\ref{thm:main} and a polynomial bound is concentrated
in Proposition~\ref{prop:area}: the proof loses a factor $2H=32n^2$ in
each of $O(\log n)$ rounds.  The lifting lemma already has polynomial
dependence on $n$, the largest conductance, and the reciprocal of the
minimum facial area.  Thus a construction with polynomially bounded
conductances and minimum facial area at least $n^{-O(1)}$ would give a
polynomial integer realization.  Improving the cumulative area loss
is a natural next step.

\subsection{Two polynomial coordinate ranges}
The construction moves all three coordinates in the final rounding step.
It therefore does not combine directly with the two polynomial ranges
of Pak and Wilson~\cite{PW}.  An intermediate question is whether every
triangulation has an integer convex realization in a box
\[
 [0,n^{O(1)}]\times[0,n^{O(1)}]\times[0,n^{O(\log n)}].
\]
This requires control of the planar resolution and the lifting heights
at different scales.  The uniform estimate proved here does not supply
that additional control.

\subsection{General polyhedral graphs}
The triangulation hypothesis enters both the positive facial-area formula
and the rounding argument.  Triangulating a nonsimplicial face and then
applying Theorem~\ref{thm:main} gives extra edges; the construction does
not force the small triangles to lie in one plane.  Polarity also has a
quantitative cost.  Igamberdiev and Schulz~\cite{IS16} prove that a
simplicial polytope with $N$ vertices, maximum vertex degree $d$, and
integer vertices of Euclidean norm at most $A$ has a dual realization with coordinate
bound $O(NA^{3d+9})$.  This is useful when $d$ is controlled, but by itself
does not extend the present theorem to all polyhedral graphs.

\vskip.3cm

\textcolor{blue}{
\subsection*{AI disclaimer}
Except for mild editing by the author, this paper is fully written by
ChatGPT-6 Pro.  Except for a few carefully chosen prompts, the author
made no mathematical contribution to the paper and takes
no credit for obtaining them.
}

\vskip.5cm
\end{document}